\documentclass[final,notitlepage,12pt,reqno,tbtags]{amsart}
\usepackage{graphicx,slashed}
\usepackage{calc}
\usepackage{url}
\usepackage{mathrsfs}
\usepackage{geometry}
\usepackage{indentfirst}
\usepackage[normalem]{ulem}
\usepackage{float}
\usepackage{amsmath,amsthm}
\usepackage{enumitem}
\setenumerate{align=left, leftmargin=0pt,labelsep=.5em, labelindent=0\parindent,listparindent=\parindent,itemindent=*}
\usepackage{array}
\usepackage{empheq}
\usepackage{caption}[2012/02/19]
\usepackage{longtable,lscape}
\usepackage{amssymb,bm,amsfonts,colonequals}

\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathcal{R}}
\newcommand{\Pl}{\mathbb{P}}
\newcommand{\rad}{\operatorname{rad}}
\DeclareMathOperator{\ord}{ord}

\begin{document}

\title[Ratios of sums of like powers]{The ratio of two sums of like powers does not cover all positive rationals\\
{\large A uniform conditional proof under the LPS conjecture and the four-term $abc$ inequality with exceptional set}}

\author{Sun, Yangfan}
\date{December 13, 2026}

\subjclass[2020]{11D41, 11G50, 11P55}
\keywords{equal sums of like powers, four-term $abc$, rational points, truncated counting, Weyl's inequality}

\begin{abstract}
Given an integer $n\ge 5$, consider the function of four positive integers
$(a,b,c,d)\longmapsto \dfrac{a^n+b^n}{c^n+d^n}$.
Under the LPS conjecture and the four-term inequality of Section 1, we prove a result stronger than the non-surjectivity of each individual exponent: for a set of primes $p$ of relative density $1$, the positive integer $4p^2$ is simultaneously avoided by every integer $n\ge 5$. In particular, in the fifth-power case, the squares of almost all primes are themselves avoided. The proof treats the exceptional algebraic curves permitted by the four-term $abc$ inequality, and gives an exponent bound on representable prime powers. No a priori restriction on the sizes of the four bases is needed.
\end{abstract}

\maketitle

\section{The problem and the hypotheses}

Let $\Z_{>0}$ be the positive integers and $\Q_{>0}$ the positive rationals, and set
\[
\R_n=\Big\{\frac{a^n+b^n}{c^n+d^n}\;:\;a,b,c,d\in\Z_{>0}\Big\}.
\]
Clearing denominators does not change the ratio, so the set obtained by allowing positive rational bases is also exactly $\R_n$.

\medskip
\noindent The question addressed in this paper is whether $\R_n=\Q_{>0}$ for a given integer $n\ge 5$, and whether the union $\bigcup_{n\ge 5}\R_n$ equals $\Q_{>0}$.

\begin{thm}
Under hypotheses (L) and (H) of Section 1, as $X\to\infty$,
\[
\#\{p\text{ prime}:\;X<p\le 2X,\;4p^2\in \bigcup_{n\ge 5}\R_n\}\ll X^{49/50}.
\]
In particular there exist infinitely many positive integers $q$ such that $q\notin \R_n$ for every integer $n\ge 5$.
\end{thm}

\noindent\textbf{What the conclusion says.} Each $\R_n$ contains $1$ and all $n$-th powers of positive rationals. The theorem asserts that the union of these sets still omits infinitely many positive rationals. It does not specify any particular small prime as satisfying the conclusion. For the four-term $abc$ inequality, we explicitly retain its allowable exceptional algebraic curves.

\subsection*{Why one must control all exponents at once}
Even if for each fixed $n$ the value $4p^2$ is attained only on a density-zero set of primes, one cannot pass directly to the union over infinitely many such sets: every singleton set has density zero, yet their union can be all primes. We first single out a family of algebraic curves independent of $n$, estimate the total contribution of all large exponents uniformly, and only then treat the finitely many remaining exponents one by one.

\subsection*{Guide to the paper}
Section 1 treats the elementary cases. Sections 2--5 set up the uniform reduction. Sections 6--12 prove the counting bound for a fixed exponent. Section 13 combines the estimates; Appendix A proves the exponential-sum bound, Appendix B weakens the LPS assumption to finiteness of equal sums of like powers, and Appendix C lists the references.

\section{The two hypotheses and the exponents that can be handled directly}

\subsection*{Hypothesis (L)}
\textbf{The Lander--Parkin--Selfridge conjecture.} Let $m\ge 5$. If positive integers satisfy
\[
\sum_{i=1}^{u} x_i^m=\sum_{j=1}^{v} y_j^m,\qquad x_i\ne y_j\ (1\le i\le u,\ 1\le j\le v),
\]
then $u+v\ge m$. Repetitions of bases on the same side are allowed. See [1], p.~458, problem (c). The main proof uses only the case $u=v=2$. Explicitly,
\[
a^m+b^m=c^m+d^m\quad\Longrightarrow\quad \{a,b\}=\{c,d\}\ \text{as multisets}. \tag{1.1}
\]
If there is no common base across the two sides, then $4\ge m$, a contradiction. If a pair coincides, cancelling it leaves the remaining bases equal as well. Clearing denominators shows that (1.1) also holds for positive rationals.

\subsection*{Hypothesis (H)}
\textbf{Four-term $abc$ with exceptional set.} For a nonzero integer $M$, let $\rad(M)=\prod_{\ell\mid M}\ell$, the product over the distinct positive primes. Let
\[
\Pi=\{[z_1:z_2:z_3:z_4]\in\Pl^3:\;z_1+z_2+z_3+z_4=0\}.
\]
For every $\epsilon>0$ there exist a proper closed subset $Z_\epsilon\subsetneq \Pi$ defined over $\Q$ and a constant $C_\epsilon$, such that for any point $z\notin Z_\epsilon$ whose four coordinates are nonzero integers with overall greatest common divisor $1$,
\[
H(z)\colonequals\max_i|z_i|\le C_\epsilon\,\rad(z_1z_2z_3z_4)^{1+\epsilon}. \tag{1.2}
\]
The coordinates are required to be coprime as a quadruple; pairwise common factors are allowed. $Z_\epsilon$ may contain curves, but it must not depend on the point under consideration. We use this precise version, see [2].

\subsection*{Two short proofs}

\paragraph{Even exponents.} Let $n\ge 4$ be even and let $v_\ell$ denote the usual $\ell$-adic valuation. Put $t=\min(v_2(a),v_2(b))$ and factor out $2^{nt}$. At least one of the two remaining bases is odd. If exactly one is odd, the power sum is odd. If both are odd, the power sum is $2$ modulo $4$. Therefore
\[
v_2(a^n+b^n)\equiv 0,1\pmod n,\qquad v_2(q)\equiv 0,\pm 1\pmod n\quad(q\in \R_n).
\]
For an odd prime $p$ one has $v_2(4p^2)=2$, hence $4p^2\notin \R_n$ unconditionally.

\paragraph{Exponents at least seven.} If $2\in\R_n$, then $a^n+b^n=c^n+c^n+d^n+d^n$. After cancelling the common terms across the two sides, the numbers of terms on the two sides differ, so both sides cannot be empty; positivity excludes one side being empty. The full (L) then gives $n\le 6$. This yields the required counterexample for $n\ge 7$. More generally, let $r,s$ be coprime positive integers with $r\ne s$. If $r/s\in\R_n$, repeat the pair of bases in the numerator $s$ times and the pair in the denominator $r$ times; the same argument gives $n\le 2(r+s)$. Since $r+s\ge 3$, this procedure gives no counterexample in the fifth-power case.

\paragraph{Relation to the main theorem.} If one only needs non-surjectivity for each exponent separately, the remaining work concentrates on $n=5$. If one wants a single number to avoid all exponents, one must also control the intermediate exponents as the candidate grows with $p$. Section 5 supplies this uniform estimate.

\section{Why prime squares lie on one fixed finite family of curves}

For fixed $A\in\{1,4\}$, define
\[
E_A(X)=\#\{p\text{ prime}:\;X<p\le 2X,\ \exists\text{ odd }n\ge 5,\ Ap^2\in\R_n\}.
\]
We shall prove $E_A(X)\ll X^{49/50}$. Here and below $F\ll G$ means that there is a constant $C$ independent of $X$ with $|F|\le CG$. Finitely many primes independent of $X$ may be deleted. Take an odd prime $p$ and reduce the four positive integer bases in
\[
a^n+b^n=Ap^2(c^n+d^n) \tag{2.1}
\]
to a quadruple that is coprime as a whole. One has to be careful in writing (2.1) as primitive coordinates on $\Pi$.

\subsection{Two kinds of primitivization}
If $p$ does not divide both $a$ and $b$, start from the quadruple $(a^n,b^n,-Ap^2c^n,-Ap^2d^n)$. If $p\mid a,b$, write $a=pa'$, $b=pb'$; after cancelling $p^2$ start from $(p^{n-2}{a'}^n,p^{n-2}{b'}^n,-Ac^n,-Ad^n)$. In the second case $p$ does not divide both $c$ and $d$. In both cases the overall greatest common divisor $g_0$ of the quadruple divides $A$. Indeed $p\nmid g_0$, and for $\ell\ne p$ at least one of the four original bases is an $\ell$-adic unit, so the valuation of the corresponding coordinate is at most $v_\ell(A)$.

Let $z$ be the point obtained after dividing by $g_0$, put $M=H(z)$ and $R_z=\rad(z_1z_2z_3z_4)$. In the first case $M\ge p^2$ and
\[
R_z\le Ap\,abcd\le Ap\,(g_0M)^{4/n}(Ap^2)^{-2/n}\ll M^{4/n}p^{1-4/n}\le M^{1/2+2/n}.
\]
Here $p\le M^{1/2}$ and $1-4/n>0$; the last exponent comes from $4/n+(1-4/n)/2$. In the second case $M\ge p^{n-2}/A$ and
\[
R_z\le Ap\,a'b'cd\ll M^{4/n}p^{4/n-1}\le M^{4/n}.
\]
Here one uses $a',b'\le (g_0M/p^{n-2})^{1/n}$ and $c,d\le (g_0M/A)^{1/n}$, so the exponent of $p$ is $1-2(n-2)/n=4/n-1<0$. Thus in both cases $R_z\ll M^{9/10}$, with a constant uniform in $n\ge 5$. This is precisely the advantage of choosing $p^2$.

\subsection{Fixing the exceptional set}
Take $\epsilon=1/10$. If $z\notin Z_{1/10}$, then (1.2) gives $M\ll M^{99/100}$, so $M$ is bounded uniformly. Since also $M\ge p^2/A$, for sufficiently large $p$ all solutions, for all exponents, lie on the single $Z=Z_{1/10}$. Since $\Pi$ is a projective plane, $Z$ is a union of at most finitely many curves and finitely many points. These curves will not be ignored below.

\paragraph{Two facts used later.} First, for $\ell\nmid Ap$ each $v_\ell(z_i)$ is a multiple of $n$. Second, with $h_\Pi=\log M$ one has $h_\Pi\ge (n-2)\log 2-\log A$: this is immediate in the second case, and in the first case (2.1) ensures that at least one of $a,b$ is at least $2$.

\section{Heights, good primes and truncated counting}

This section lists the standard curve theory used, with the details needed to apply it here. All logarithms are natural. Points on curves are counted over an algebraic closure. When passing to an algebraic closure of $\Q$, the Galois action puts the conjugates of a closed point into one orbit, so a closed point of degree $d$ contributes $d$ geometric points.

\subsection{Normalization and heights}
The smooth projective normalization of an irreducible curve is the smooth projective curve with the same function field. The normalization is an isomorphism over the smooth locus of the original curve. If a geometrically irreducible component is not defined over $\Q$, its rational points lie in the intersection with a distinct Galois conjugate component; two distinct curves meet in finitely many points. Hence for finitely many curves we may first treat these points, the singular points and the finitely many deleted points separately, and then work on a smooth projective geometrically irreducible curve $C$ defined over $\Q$.

Let $g$ be the genus of $C$. If $C$ has no rational point there is nothing to treat. Choose a rational divisor of degree $1$, let $h$ be its logarithmic height, and add a constant so that $h\ge 1$. A divisor is a finite formal sum of points with integer multiplicities, and its degree is the sum of the multiplicities. For a rational divisor $D$ let $h_D$ denote its height. We use additivity of heights, the pullback property, and the lower bound for the height of a positive-degree divisor, all up to bounded error; see [3,4]. Thus for every $\eta>0$,
\[
|h_D(P)-(\deg D)h(P)|\le \eta h(P)+O_\eta(1). \tag{3.1}
\]
Indeed, if $B$ is the chosen degree-one divisor, then for a large integer $k$ both divisors $B\pm k(D-(\deg D)B)$ have degree $1$, and the lower height bounds on both sides give (3.1) with $1/k$ arbitrarily small. For the projective line one takes the height $\log\max(|s|,|t|)$ of coprime coordinates $[s:t]$, and the error in (3.1) can be taken to be $O(1)$.

\subsection{Contact with a finite point set}
A finite point set $D$ invariant under Galois action is also regarded as a divisor with multiplicity $1$ at each point. Outside a fixed finite set of bad primes one can simultaneously make the curve model smooth, the reductions of these points pairwise distinct, and the zeros and poles of the finitely many functions involved keep their multiplicities. The reason is that the defining equations, the smoothness conditions, the separation of points and the local decomposition of zeros and poles involve only finitely many algebraic data. One may clear denominators in the fixed number field splitting all these points and then delete the primes dividing discriminants, coinciding reductions and non-unit coefficients.

If $P\in C(\Q)\setminus D$ reduces at a good prime $\ell$ to $B_0\in D$, define the order of contact $t_\ell=v_\ell(u(P))\ge 1$ using a local parameter $u$ at $B_0$. Here one works over an unramified extension and the valuation still takes integer values. Changing the parameter only multiplies by a unit. If a function $f$ has order $m$ at $B_0$, writing $f=u^m$ times a unit gives $v_\ell(f(P))=mt_\ell$; for a pole, $m$ is negative.

Let $N_D^{(1)}(P)$ be the sum of $\log\ell$ over the good primes at which contact occurs, each prime counted once. If a weighted divisor $W=\sum_{B\in D}w_B B$ is defined over $\Q$ with non-negative rational weights, then
\[
\sum_{\ell\text{ in contact with }D} w_{B_0(\ell)}\,t_\ell\log\ell\le h_W(P)+O(1). \tag{3.2}
\]
This is the local height formula for an effective divisor. The local terms at good primes are exactly the terms on the left; the finitely many remaining places and the archimedean place have bounded below local heights. Clearing the denominators of the weights gives the rational-weight case.

\section{Deducing the curve estimate from the four-term inequality}

\begin{lem}
Under (H), let $C,h,g,D$ be as in Section 3 and let $r=\#D$. For every $\eta>0$ and every $P\in C(\Q)\setminus D$,
\[
(2g-2+r-\eta)h(P)\le N_D^{(1)}(P)+O_\eta(1). \tag{4.1}
\]
The constants may depend on the fixed curve, the marked point set and the deleted finite set of primes. Adding or deleting finitely many primes changes the right-hand side only by a bounded amount.
\end{lem}

\subsection{First recovering the three-term inequality}
Fix $\epsilon>0$. On the plane $\Pi$ consider the family of lines
\[
[u:v]\longmapsto [u:v:-\lambda(u+v):-(1-\lambda)(u+v)],\qquad \lambda\in\Q\setminus\{0,1\}.
\]
These lines are pairwise distinct, so one of them is not contained in $Z_\epsilon$. It meets $Z_\epsilon$ in finitely many points only. Fix such a $\lambda$ and let $q$ be its denominator. For coprime integers $u,v$ with $uv(u+v)\ne 0$, the common divisor of the four coordinates after clearing denominators divides $q$, and the radical exceeds $\rad(uv(u+v))$ by at most a fixed factor. Applying (1.2) and absorbing the finitely many exceptional points into the constant gives
\[
\max(|u|,|v|,|u+v|)\ll_\epsilon \rad(uv(u+v))^{1+\epsilon}. \tag{4.2}
\]

\subsection{Pullback via a Belyi map}
By the Belyi theorem with prescribed points [3], there is a nonconstant morphism $f:C\to\Pl^1$ defined over $\Q$ such that all branch values and all points of $f(D)$ lie in $\{0,1,\infty\}$. Let $b$ be its degree and let $T=f^{-1}\{0,1,\infty\}$, each point counted once. Riemann--Hurwitz gives $2g-2=-2b+3b-\#T$, i.e.\ $\#T=b+2-2g$.

If $P\notin T$, write $f(P)$ as a reduced fraction $u/v$ and apply (4.2) to $u,v-u,v$. A good prime divides $uv(v-u)$ if and only if $P$ makes contact with $T$. Bad primes are counted only once in the radical, so
\[
h_{\Pl^1}(f(P))\le (1+\epsilon)N_T^{(1)}(P)+O_\epsilon(1).
\]
By (3.1) the left-hand side is at least $(b-\delta)h(P)-O_\delta(1)$. By (3.2) and (3.1), the over-counted $N_{T\setminus D}^{(1)}$ is at most $(\#T-r+\delta)h(P)+O_\delta(1)$. Hence the coefficient of $h(P)$ in the lower bound for $N_D^{(1)}$ may be taken to be
\[
(b-\delta)/(1+\epsilon)-(\#T-r+\delta).
\]
Letting $\delta,\epsilon$ tend to zero, this coefficient approaches $2g-2+r$ arbitrarily closely. Absorbing the finitely many rational points of $T\setminus D$ into the constant gives (4.1).

\subsection{Counting points on curves of positive genus}
If $g\ge 1$, fix $P_0\in C(\Q)$; the map $P\mapsto [P-P_0]$ embeds $C$ into its Jacobian. If two distinct points had the same image, there would be a function of degree $1$, forcing $C$ to be the projective line. By the Mordell--Weil theorem and the Néron--Tate height theory [4,5], the group of rational points modulo torsion is a lattice of rank $\rho$ carrying a positive definite quadratic form. It comes from a symmetric ample divisor, and after pullback is $O(h+1)$ by (3.1). Hence there are at most $O((1+\log X)^{\rho/2})$ points with $h(P)\ll\log X$.

\section{Handling all sufficiently large odd exponents at once}

Return to the plane $\Pi$ and the fixed closed set $Z$ of Section 2. Exclude the lines with a zero coordinate and the lines where two terms cancel. The former are incompatible with positivity; the latter yield only an equality of the form $a^n=Ap^2c^n$, whose two sides have $p$-adic valuations congruent to $0$ and $2$ modulo $n$ respectively. Since $h_\Pi\ge 2\log p-\log A$, the fixed finite point sets involve only bounded $p$. By Section 3 it suffices to treat the smooth projective normalizations of the remaining curves.

\subsection{Every relevant curve has a positive coefficient}
On a normalization $C$ the four coordinates pull back to sections of the same line bundle of degree $d_0>0$. They have no common zero. Let $D$ be the union of their zero divisors and let $r=\#D$. We claim
\[
2g-2+r>0. \tag{5.1}
\]
Every nonzero section has $d_0$ zeros counted with multiplicity, so $r\ge 1$. It remains to exclude $g=0$ with $r\le 2$. Over an algebraic closure the curve is a projective line; put the at most two points at $0,\infty$. Then all four sections are monomials $\lambda_i S^{k_i}T^{d_0-k_i}$. Their sum is zero, so the coefficients in each group of equal exponents sum to zero. Since the map is nonconstant there are at least two groups, and each group has at least two terms. This gives exactly two cancelling pairs, which have already been excluded. The claim follows.

By (3.1), $h_\Pi=d_0h+O(\eta h)+O_\eta(1)$. In (4.1) take $\eta$ less than half of the left-hand side of (5.1). Taking the minimum of the positive coefficients over the finitely many curves gives $\gamma>0$ independent of $n,p$. For instance, one may first take $(2g-2+r)/(4d_0)$ for each curve, since $h_\Pi\le 2d_0h+O(1)$. Thus
\[
\gamma h_\Pi\le N_D^{(1)}(P)+O(1)\le \frac{4}{n}h_\Pi+\log p+O(1). \tag{5.2}
\]
The last step uses that if a good prime makes contact with $D$, then at least one primitive coordinate vanishes modulo that prime; except for $p$ and the primes dividing $A$, this coordinate has valuation at least $n$. Adding the $\log|z_i|$ gives the bound. If no relevant curve exists, all large primes are already excluded.

\subsection{Counting simultaneously, and which small exponents remain}
Fix a sufficiently large integer $N$ such that $4/N\le\gamma/2$ and $8/(\gamma N)\le 4/5$. If $n\ge N$ and $X<p\le 2X$, then by (5.2) and the height lower bound of Section 2,
\[
M\ll X^{2/\gamma},\qquad n\ll\log X.
\]
The four bases resulting from the two primitivizations are $(a,b,c,d)$ or $(a',b',c,d)$, each at most $(AM)^{1/n}$. Once the four numbers, the exponent and the type of primitivization are fixed, the equation determines $p^2$ or $p^{n-2}$ uniquely. Hence all these exponents together contribute at most
\[
O((\log X)X^{8/(\gamma N)})\ll X^{9/10}
\]
primes. This step is what makes the conclusion valid simultaneously for infinitely many exponents.

If $m\mid n$, replacing the bases by their $n/m$-th powers gives $\R_n\subseteq\R_m$. An odd $5\le n<N$ either has a prime factor $m\ge 5$, or is a power of $3$ divisible by $9$. Hence it suffices below to treat finitely many fixed $m$, of type: a prime $m\ge 5$, or $m=9$.

\section{Pulling back the exceptional curves, and the only use of LPS}

\subsection{From four bases to two ratios}
Fix $m$ and $A$ as left by Section 5. If $Ap^2\in\R_m$, let $x=a/b$ and $y=c/d$. Then
\[
G=\frac{x^m+1}{y^m+1}=Ap^2(d/b)^m,\qquad z=[x^m:1:-y^mG:-G]. \tag{6.1}
\]
From $z$ one reads off $x^m=z_1/z_2$ and $y^m=z_3/z_4$. These two rational functions are algebraically independent, so the image of $(x,y)\mapsto z$ is dense in the plane $\Pi$ and the inverse image of $Z$ is a proper closed subset of the domain. After taking the projective closure there are still only finitely many curves and finitely many points. A fixed nonzero $G$ corresponds to at most one prime $p$: two distinct primes would make $(p_1/p_2)^2$ an $m$-th power of a rational number, which valuations forbid. Hence isolated points, singular points, and curves on which $G$ is constant, contribute only finitely many primes.

\subsection{Zeros, poles, and nonzero residue classes}
On the normalization $C$ of a remaining curve, let $D=\{B: m\nmid d_B\}$, where $d_B=\ord_B(G)$. Let $r=\#D$, and for $B\in D$ put $e_B=m/\gcd(m,d_B)$. Then $e_B\ge 3$. Delete the finitely many bad primes, including those dividing $A$, and arrange that all zeros and poles remain separated at good primes. For sufficiently large $p$, (6.1) requires
\[
d_{B(p)}t_p\equiv 2\pmod m,\qquad e_{B(\ell)}\mid t_\ell\quad(\ell\ne p\text{ a good prime in contact with }D). \tag{6.2}
\]
The first congruence forces $p$ to make contact with $D$, and since $m$ is odd, $e_{B(p)}=m$. Since the principal divisor has degree zero, $\sum_B d_B=0$. If there were only one nonzero residue class, its sum could not be zero modulo $m$. Hence a branch that still contributes sufficiently large primes must have $r\ge 2$. If $g\ge 1$, (3.2) with weights $1/e_B$ gives
\[
N_D^{(1)}(P)\le (r/3+\eta)h(P)+\log p+O_\eta(1).
\]
Comparing with (4.1), and since $2g-2+2r/3>0$, we get $h(P)\ll\log X$. Section 4.3 gives at most $(\log X)^{O(1)}$ points. In the remaining case $g=0$ with a rational point, Riemann--Roch gives a nonconstant function with a single simple pole at that rational point, so $C\simeq\Pl^1$.

\subsection{The case of exactly two marked points}
The two points have orders modulo $m$ that are mutually opposite, and both are invertible, hence distinct. Galois action preserves the order, so each point is rational. Choose a coordinate $T$ putting them at $0,\infty$. Factoring over $\Q$ into irreducible factors gives
\[
G(T)=\kappa T^iW(T)^m,\qquad \kappa\in\Q^*,\ W\in\Q(T)^*,\ \gcd(i,m)=1.
\]
Choose $b$ with $bi\equiv 1\pmod m$. After substituting $T=\kappa^{-b}u^m$, $G$ becomes an $m$-th power of a rational function. If there is one point of interest, then on a nearby open interval $x,y$ are finite and positive. Since $m$ is odd, the above rational parametrization is dense in the real axis, and after deleting finitely many exceptions, there are infinitely many $T$ in the interval with $G=L^m$, $L\in\Q_{>0}$.

From $x^m+1=(Ly)^m+L^m$ and (1.1) one deduces $x=y$ or $xy=1$: the multiset identity $\{x,1\}=\{Ly,L\}$ admits exactly the two pairings $(x=Ly,\ 1=L)$ and $(x=L,\ 1=Ly)$. At least one of the two relations holds at infinitely many points, hence is an identity. Therefore $G=1$ or $G=x^m$, each contradicting $r=2$. This is the only use of (L) in the main proof.

\section{Height bounds on the projective line and factorization into integral forms}

\subsection{Keeping the multiplicities of the special prime}
Now $C=\Pl^1$ and $r\ge 3$. Write $P=[s:t]$ with $s,t$ coprime integers and $H=\max(|s|,|t|)$. Let $j$ be the least positive residue of $t_p$ modulo $m$, so $1\le j<m$. For a good prime $\ell\ne p$ in contact with $D$, (6.2) gives $1\le t_\ell/e_{B(\ell)}$. At $p$ one has $1\le t_p/m+1-j/m$. By (3.2) and the height formula on the line,
\[
N_D^{(1)}(P)\le \Big(\sum_{B\in D}\frac{1}{e_B}\Big)\log H+(1-j/m)\log p+O(1).
\]
Put $\Delta=\sum_{B\in D}(1-1/e_B)-2$. Combining with (4.1),
\[
(\Delta-\eta)\log H\le (1-j/m)\log p+O_\eta(1).
\]
If $\Delta>0$ then
\[
H\le X^{h_0+o(1)},\qquad h_0=\frac{1-j/m}{\Delta}. \tag{7.1}
\]
Throughout, $F\le X^{a+o(1)}$ means $F\ll_\delta X^{a+\delta}$ for every $\delta>0$. Here one first takes $\eta$ sufficiently small and then lets $X$ grow. The estimates below are carried out for the finitely many possible $j$ separately.

\subsection{Two possible denominators}
\paragraph{Type I.} If all $e_B=m$, then
\[
\Delta=r(1-1/m)-2>0,\qquad h_0=\frac{m-j}{(r-2)m-r}.
\]
This covers all primes $m\ge 5$ and part of the case $m=9$. For $r=3,4,\ge 5$ one has respectively $h_0\le 2,\,2/3,\,2/5$. These bounds are attained or controlled at $j=1$, $m=5$.

\paragraph{Type II.} Only $m=9$ is possible. Suppose $k_9$ points satisfy $e_B=9$ and the remaining points have $e_B=3$. The point in contact with $p$ has $3\nmid d_B$, and the sum of all orders is zero, so $2\le k_9<r$. Then
\[
\Delta=(6r+2k_9-18)/9>0,\qquad h_0=\frac{9-j}{6r+2k_9-18}.
\]

\subsection{Writing the Galois orbits of the points as binary forms}
Each orbit is represented by a primitive irreducible homogeneous integral form $F_i(s,t)$ of degree $f_i$, the size of the orbit. The point at infinity is represented using $t$. Points in the same orbit share $d_i,e_i$, and $\sum_i f_id_i\equiv 0\pmod m$. Delete the finitely many bad primes arising from discriminants, resultants of distinct factors, and constant coefficients. At a good prime, primitivity of the coordinates ensures that at most one factor is divisible by the prime, and its valuation is exactly the order of contact, since the roots are distinct. Hence
\[
F_i(s,t)=b_i p^{j_i}w_i^{e_i},\qquad |F_i(s,t)|\ll H^{f_i},\qquad w_i\in\Z_{>0}. \tag{7.2}
\]
Exactly one factor has $j_i=j$, the others have $j_i=0$. The residues of the exponents of bad primes modulo $e_i$, and the signs, are absorbed into $b_i$, so $b_i$ takes only finitely many nonzero integer values. In particular a factor carrying $p$ must satisfy $j\le f_ih_0$, otherwise no solution exists for large $X$.

\section{Linear forms, quadratic norms, and square-root congruences}

In what follows $Y$ denotes the uniform height bound given by (7.1), so $H\le Y=X^{h_0+o(1)}$. All binary forms are fixed. Counting all pairs with $|s|,|t|\le Y$ gives $O(Y^2)$. Below we explain how to use (7.2) to save one or two variables in the count.

\subsection{Two elementary estimates}
For each fixed $B>0$ and $1\le n\le X^B$, the number of positive divisors satisfies $\tau(n)=X^{o(1)}$. Indeed, given $\delta>0$, for sufficiently large primes $\ell$ one has $a+1\le 2a\le \ell^{a\delta}$; for the finitely many small primes $(a+1)\ell^{-a\delta}$ is bounded independently of $a$; multiplying gives $\tau(n)\ll_\delta n^\delta$.

Fix a nonzero integer $D$. For $1\le k\le X^B$, the congruence $a^2\equiv D\pmod k$ has at most $X^{o(1)}$ residue classes. For $\ell^b\parallel k$ write $d=v_\ell(D)$. If $b\le d$ there are $\ell^{\lfloor b/2\rfloor}$ roots. If $b>d$ a solution requires $d$ even; dividing out $\ell^d$ leaves a unit square-root problem modulo $\ell^{b-d}$, and each root has $\ell^{d/2}$ lifts. At an odd prime there are at most two unit roots, since each root lifts uniquely; modulo $2^a$ there are at most four, since of the sum and difference of two odd roots exactly one has valuation $1$ and the other is divisible by $2^{a-1}$. Multiplying over primes by the Chinese remainder theorem gives $O_D(\tau(k))$.

\subsection{A uniform bound for the norm equation}
\begin{lem}
Let $D,N$ be nonzero integers with $|D|,|N|\le X^B$. The equation
\[
U^2-DV^2=N \tag{8.1}
\]
has at most $X^{o(1)}$ integer solutions with $|U|,|V|\le X^B$, uniformly in such $D,N$.
\end{lem}

If $D$ is a square, factor into two integer factors; the count is at most $2\tau(|N|)$. Otherwise, in the ring of integers of the quadratic field $\Q(\sqrt D)$, the element $\alpha=U+V\sqrt D$ is an algebraic integer with $(\alpha)(\bar\alpha)=(N)$. By unique factorization of ideals, there are at most two prime ideals above each rational prime, with ramification index at most $2$. Hence there are at most
\[
\prod_{\ell\mid N}(2v_\ell(N)+1)^2\le \tau(|N|)^4=X^{o(1)}
\]
choices for the principal ideal $(\alpha)$. Generators of the same principal ideal differ by a unit. In an imaginary quadratic field there are at most six units. In a real quadratic field, if a unit has absolute value $z>1$ under one embedding, then $z+z^{-1}$ or $z-z^{-1}$ is a positive integer, and if the former is an integer it is at least $3$. Hence $z\ge (1+\sqrt5)/2$. Also both embeddings of $\alpha$ are at most $X^{O_B(1)}$ in absolute value, and their product is at least $1$, so both are at least $X^{-O_B(1)}$. Taking logarithms, distinct absolute values are a fixed distance apart, and equal absolute values differ only by sign. Each ideal thus gives $O_B(\log X)$ generators, proving the lemma.

\subsection{For factors not containing the special prime}
If $j_i=0$, a linear form takes $O(Y^{1/e_i})$ values, each giving $O(Y)$ integer pairs. Two distinct linear forms determine a unique pair of rational coordinates. An irreducible quadratic form $Q=as^2+bst+ct^2$ with $a\ne 0$ satisfies $4aQ=(2as+bt)^2-(b^2-4ac)t^2$. By Lemma 3, each value gives $X^{o(1)}$ integer pairs, so at most $Y^{2/e_i}X^{o(1)}$ pairs in total.

\section{Excluding orbit by orbit of the marked points}

Fix the curve, $j$, and one of the finitely many choices of constants in (7.2). In this section “carries $p$” means $j_i=j$, and “does not carry $p$” means $j_i=0$. Since each parameter point corresponds to at most one $p$, a bound on the number of parameter points is also a bound on the number of primes sought.

\subsection{Type I, all $e_B=m$}
For $r\ge 5$ we have $h_0\le 2/5$, and counting parameter pairs directly gives $O(Y^2)\le X^{4/5+o(1)}$.

For $r=4$ we have $h_0\le 2/3$. No linear form can carry $p$, since otherwise $1\le j\le h_0$. If there is a linear form, Section 8.3 gives $O(Y^{1+1/m})\le X^{4/5+o(1)}$. If there is no linear form, the orbit sizes are either $4$ or $2+2$. A single orbit of size $4$ would require $4d_1\equiv 0\pmod m$, contradicting $\gcd(d_1,m)=1$ and $m\ge 5$. Of the two quadratic orbits at least one does not carry $p$, giving at most $Y^{2/m}X^{o(1)}$ parameter points.

For $r=3$ a single cubic orbit would require $m\mid 3d_1$, impossible for the same reason, including $m=9$. If there are three linear forms, take two that do not carry $p$; they are linearly independent, so there are at most $O(Y^{2/m})\le X^{4/5+o(1)}$ parameter points. If there is one linear and one quadratic form and the linear one carries $p$, the quadratic one gives the same exponent bound.

\paragraph{The only remaining case.} The three marked points consist of one rational point and a pair of conjugates. The one carrying $p$ is exactly the quadratic form. Sections 10--12 treat this case.

\subsection{Type II, $m=9$ and some $e_B=3$}
$k_9=2$: both points with $e_B=9$ are rational. Otherwise they form a conjugate pair with the same order $d$, the remaining orders are multiples of $3$, and the vanishing of the total sum gives $3\mid 2d$, contradicting $3\nmid d$. The factor carrying $p$ must be one of these two linear forms. If $r\ge 4$, then $h_0\le 8/(24+4-18)=4/5<1$, impossible. If $r=3$, the third point is rational as well. Taking the two linear forms not carrying $p$ gives
\[
O(Y^{1/9+1/3})\le X^{8/9+o(1)},\qquad h_0\le 2.
\]

$k_9\ge 3$: if $r\ge 5$, then $h_0\le 8/(30+6-18)=4/9$, and counting parameter pairs directly gives $O(Y^2)\le X^{8/9+o(1)}$. If $r=4$, then $k_9=3$; the only point with $e_B=3$ is rational and cannot carry $p$, and the corresponding linear form gives
\[
O(Y^{1+1/3})\le X^{8/9+o(1)},\qquad h_0\le 2/3.
\]
Since Type II requires $k_9<r$, there are no other cases. Thus, apart from the single case displayed above, all genus-zero curves have obtained a counting bound of at most $X^{8/9+o(1)}$.

\section{One linear form and one quadratic form containing the special prime}

\subsection{The fixed linear change of variables}
Let the linear form be $L$ and the quadratic form be $Q$. Choose an integral linear form $T$ independent of $L$, and write
\[
Q=\alpha T^2+\beta TL+\lambda L^2,\qquad 4\alpha Q=(2\alpha T+\beta L)^2-(\beta^2-4\alpha\lambda)L^2.
\]
Since $Q$ is irreducible over $\Q$, $\alpha\ne 0$ and the discriminant is a non-square rational. Take a fixed positive integer $K$ clearing denominators so that $U=K(2\alpha T+\beta L)$ is an integral linear form and $D=K^2(\beta^2-4\alpha\lambda)$ and $4K^2\alpha$ are integers. Then for fixed nonzero integers $b,c$, (7.2) gives
\[
L=cv^m,\qquad U^2-DL^2=bp^jw^m,\qquad v,w\in\Z_{>0}. \tag{10.1}
\]
Here $D$ is not a square in $\Q$, and $|U|,|L|\ll Y$. By the adjugate matrix of the transformation, $g_1=\gcd(U,L)$ divides the two integers obtained by multiplying the determinant of the transformation by $s$ and by $t$. Since $\gcd(s,t)=1$, $g_1$ divides a fixed nonzero determinant.

\subsection{The exponent of the special prime}
Here $r=3$, and (7.1) and (10.1) give
\[
h_0=\frac{m-j}{m-3},\qquad v\le X^{h_0/m+o(1)},\qquad w\le X^{(2h_0-j)/m+o(1)}. \tag{10.2}
\]
If $j\ge 3$ then $h_0\le 1$, so $2h_0-j<0$, contradicting $w\ge 1$. If $j=2$ then $h_0\le 3/2$, so $v\le X^{3/10+o(1)}$ and $w\le X^{1/5+o(1)}$. Fixing $v,w$ and using
\[
U^2-bw^mp^2=Dc^2v^{2m},
\]
the right-hand side is nonzero and all coefficients and variables are at most fixed powers of $X$. Even though $bw^m$ varies with $w$, Lemma 3 gives at most $X^{o(1)}$ pairs $(U,p)$. Hence $j=2$ contributes at most $X^{1/2+o(1)}$ in total.

\subsection{The case $j=1$: a square-root congruence}
Put
\[
k=\frac{w^m}{\gcd(w^m,g_1^2)},\qquad k\asymp w^m.
\]
Here $\asymp$ means the ratio is bounded above and below by positive constants. Since $w^m\mid g_1^2((U/g_1)^2-D(L/g_1)^2)$, the integer in parentheses is divisible by $k$. If a prime divided both $k$ and $L/g_1$, it would also divide $U/g_1$, a contradiction. Hence for $k>1$ we can take $a_0\equiv (U/g_1)(L/g_1)^{-1}\pmod k$. Multiplying $U/g_1\equiv a_0L/g_1$ back by $g_1$ gives
\[
a_0^2\equiv D\pmod k,\qquad U\equiv a_0cv^m\pmod k. \tag{10.3}
\]
For $k=1$ the congruence is an empty constraint. Once $w$ is fixed, $g_1$ has only boundedly many choices and $a_0\bmod k$ has at most $X^{o(1)}$ choices. The second congruence retains $v$, which will matter in the fifth-power case.

\section{Counting in intervals, and rational approximation in the fifth-power case}

\subsection{First count by the size of $w$}
Let $V,W$ be the bounds for $v,w$ in (10.2), and take $j=1$. Fix $v,w$ and a residue class from (10.3). By (10.1), $|U^2-DL^2|\le 2|b|Xw^m$. Hence $U^2$ lies in a non-negative interval of length at most $4|b|Xw^m$. Applying $\sqrt{b'}-\sqrt{a'}\le\sqrt{b'-a'}$ to the endpoints, $U$ lies in at most two intervals each of length $O(X^{1/2}w^{m/2})$. Counting in one residue class modulo $k$, and using $k\asymp w^m$, the total contribution for fixed $v,w$ is at most
\[
X^{o(1)}(1+X^{1/2}w^{-m/2}). \tag{11.1}
\]
Given $U,v,w$, (10.1) determines $p$. Summing over $w\le W_0\le W$ and using the convergence of $\sum_{w\ge 1}w^{-m/2}$ yields the bound $X^{o(1)}V(W_0+X^{1/2})$. If $m\ge 7$ take $W_0=W$. Then $h_0=(m-1)/(m-3)$ and the two exponents are
\[
\frac{3h_0-1}{m}=\frac{2}{m-3}\le\frac12,\qquad \frac12+\frac{h_0}{m}\le\frac12+\frac{3}{14}=\frac57.
\]
If $m=5$ then $h_0=2$ and one may take $V=X^{2/5+o(1)}$, $W=X^{3/5+o(1)}$. For $w\le X^{1/2}$, (11.1) gives at most $X^{9/10+o(1)}$ in total. Summing over the full range would give $VW$ of exact exponent $1$, which is not enough to compare with the count of primes.

\subsection{Large $w$ in the fifth-power case}
Now $w>X^{1/2}$, so $X^{5/2}\ll k\le X^{3+o(1)}$, and $|U|\ll Y\le X^{2+o(1)}$. Hence for each $v$, the congruence (10.3) leaves at most one $U$, and requires
\[
\Big\|\frac{a_0cv^5}{k}\Big\|\le X^{-1/2+o(1)}, \tag{11.2}
\]
where $\|z\|$ is the distance to the nearest integer. Take $J=\lfloor X^{3/100}\rfloor$. For a given integer $1\le h\le J$, by Dirichlet approximation there is a reduced fraction $l/q$ with
\[
1\le q\le R=\lceil 3\sqrt{k}\rceil,\qquad |ha_0cq-kl|\le k/R\le \sqrt{k}/3.
\]
This comes from placing the fractional parts of $0,\alpha,\ldots,R\alpha$ into $R$ equal intervals, where $\alpha=ha_0c/k$, and subtracting two terms in the same interval and reducing.

The integer $(ha_0cq-kl)^2-D(hcq)^2$ is divisible by $k$ by (10.3), and is nonzero since $D$ is not a square. Hence $k\le k/9+|D|h^2c^2q^2$, i.e.\ $q\gg\sqrt{k}/h$. Therefore
\[
X^{1.22}\ll q\le X^{1.5+o(1)},\qquad \Big|\frac{ha_0c}{k}-\frac{l}{q}\Big|\le\frac{1}{qR}\le q^{-2}. \tag{11.3}
\]
This lower bound excludes approximation by small denominators, and holds simultaneously for all frequencies $h$ needed.

\section{Completing the count with a fifth-degree exponential sum}

Write $e(z)=\exp(2\pi iz)$. In this section $w,g_1,a_0$ are fixed. Take $V$ to be an integer upper bound uniform over the whole range, with $V\ge X^{2/5}$; still $V=X^{2/5+o(1)}$. We bound the $v$ satisfying (11.2) over the whole range $1\le v\le V$, allowing all other conditions to be relaxed temporarily.

\subsection{The saving from Weyl's inequality}
By the fifth-degree Weyl inequality of Appendix A and (11.3), for $1\le h\le J$,
\[
\Big|\sum_{v=1}^{V}e(ha_0cv^5/k)\Big|\le V^{1+o(1)}(q^{-1}+V^{-1}+qV^{-5})^{1/16}. \tag{12.1}
\]
Here $q$ may depend on $h$. Substituting (11.3) term by term gives
\[
q^{-1}\ll X^{-1.22},\qquad V^{-1}\le X^{-2/5},\qquad qV^{-5}\le X^{3/2-2+o(1)}=X^{-1/2+o(1)}.
\]
Hence (12.1) is uniformly at most $X^{2/5-(2/5)/16+o(1)}=X^{3/8+o(1)}$. The $1/16$ comes from four finite differences and cannot be used directly as the saving exponent in $X$.

\subsection{Recovering the near-integer condition from exponential sums}
Use the non-negative Fejér kernel. Expanding the square and grouping by index differences gives
\[
K_J(z)=\frac1J\Big|\sum_{\nu=0}^{J-1}e(\nu z)\Big|^2=\sum_{|h|<J}(1-|h|/J)e(hz).
\]
If $\|z\|\le 1/(6J)$ then every $e(\nu z)$ has real part at least $1/2$, so $K_J(z)\ge J/4$. For sufficiently large $X$ the right-hand side of (11.2) is less than $1/(6J)$. Let $B$ be the number of $v$ satisfying this near-integer condition; then
\[
B\le \frac4J\sum_{v=1}^{V}K_J(a_0cv^5/k)\le \frac{4V}{J}+\frac8J\sum_{h=1}^{J-1}\Big|\sum_{v=1}^{V}e(ha_0cv^5/k)\Big| \tag{12.2}
\]
\[
\le X^{37/100+o(1)}+X^{3/8+o(1)}\le X^{3/8+o(1)}.
\]
Non-negativity of the kernel ensures that adding all $v$ does not lower the bound. The frequency sum has fewer than $J$ terms, and the factor $1/J$ in front cancels this count.

\subsection{Recovering all variables}
Each $w$ has at most $X^{o(1)}$ choices of $(g_1,a_0)$. Each admissible $v$ leaves at most one $U$, hence at most one $p$ via (10.1). Multiplying by $W\le X^{3/5+o(1)}$ gives the total contribution of this section:
\[
X^{3/5+3/8+o(1)}=X^{39/40+o(1)}. \tag{12.3}
\]
This is strictly smaller than the principal term $X/\log X$ of the prime count. The last class of curves is thus also treated.

\section{Combining the estimates, and the quantifiers of the conclusion}

\subsection{From one curve to all exponents}
Fix $A=1$ or $4$. The integer $N$ of Section 5 depends only on the fixed geometric data. By Section 5.2, the odd $5\le n<N$ are covered by finitely many $m$. For each $m$, the inverse image of (6.1) has finitely many branches. For each curve, the orbits, bad primes, $j$ and the constants in (7.2) take finitely many values. The contributions are summarized below; an entry $\theta$ means the corresponding part contributes at most $X^{\theta+o(1)}$ primes.

\begin{center}
\begin{tabular}{lll}
Source & $\theta$ & Range counted\\ \hline
Section 5 & $9/10$ & union over all odd $n\ge N$\\
Section 6 & $0$ & finite points, constant branches, positive genus, $r=2$\\
Section 9.1 & $4/5$ & Type I cases counted directly\\
Section 9.2 & $8/9$ & all of Type II\\
Section 10 & $1/2$ & last class, $j\ge 2$\\
Section 11 & $5/7$ & last class, $j=1$, $m\ge 7$\\
Section 11 & $9/10$ & last class, $j=1,m=5,w\le X^{1/2}$\\
Section 12 & $39/40$ & last class, $j=1,m=5,w>X^{1/2}$
\end{tabular}
\end{center}

After finitely many summations, $E_A(X)\le X^{39/40+o(1)}$. Since $49/50-39/40=1/200>0$, we obtain
\[
E_A(X)\ll X^{49/50}. \tag{13.1}
\]
Taking $A=4$ and using the even-exponent argument of Section 1 proves the counting part of Theorem 1.

\subsection{Relative density and simultaneous avoidance}
Split $(0,X]$ into the intervals $(X/2^{i+1},X/2^i]$ until the endpoint falls below a fixed threshold. By convergence of the geometric series, the total number of exceptional primes is still $O(X^{49/50})$. The prime number theorem gives $\pi(X)\sim X/\log X$, so the proportion of exceptional primes is at most $O(X^{-1/50}\log X)$, which tends to zero. In other words,
\[
\lim_{X\to\infty}\frac{\#\{p\le X:\ p\text{ prime and }4p^2\notin\R_n\text{ for all }n\ge 5\}}{\pi(X)}=1. \tag{13.2}
\]
This proves Theorem 1. Taking $A=1$, (13.1) also shows that for a set of primes of relative density $1$, $p^2$ is simultaneously avoided by every odd $n\ge 5$, including in particular the original fifth-power question.

\paragraph{The boundary of the proof.} The proof establishes, under the two hypotheses, the existence and count of common counterexamples. It does not compute the exceptional curves or the height constants, nor decide whether a given prime $p$ works. Given $n$ and a missing $q$, taking reciprocals and multiplying by any $n$-th power of a positive rational still gives a missing value, since both operations are invertible.

\appendix

\section{Technical appendix: a finite-difference proof of the fifth-degree Weyl inequality}

\begin{lem}
Let $V\ge 2$ be an integer and let $f(x)$ be a real polynomial with leading term $\alpha x^5$. If $\gcd(l,q)=1$, $q\ge 1$, and $|\alpha-l/q|\le q^{-2}$, then for every $\epsilon>0$,
\[
\Big|\sum_{x=1}^{V}e(f(x))\Big|\ll_\epsilon V^{1+\epsilon}(q^{-1}+V^{-1}+qV^{-5})^{1/16}. \tag{A.1}
\]
\end{lem}

This is the fifth-degree case of the classical Weyl inequality, see also [6]. We give a proof of the version used.

\subsection{Four finite differences lower a quintic phase to a linear one}
Let $S$ be the sum on the left and let $\Delta_hf(x)=f(x+h)-f(x)$. Expanding the square and grouping by the difference $h$ of the two indices gives
\[
|S|^2\le\sum_{|h|<V}\Big|\sum_{x\in I_h}e(\Delta_hf(x))\Big|,
\]
where $I_h$ is the interval of integers $x$ for which both $x$ and $x+h$ lie in the original interval. Repeating this process gives
\[
|S|^{2^k}\le (2V)^{2^k-k-1}\sum_{|h_1|,\ldots,|h_k|<V}\Big|\sum_{x\in I_{\mathbf h}}e(\Delta_{h_k}\cdots\Delta_{h_1}f(x))\Big|,
\]
where $I_{\mathbf h}$ is the interval obtained by intersecting the shift constraints, of length at most $V$. In the induction one first squares, then applies Cauchy--Schwarz to at most $(2V)^k$ terms, and finally groups by differences. The prefactor exponent changes from $a_k$ to $2a_k+k$, and $a_1=0$ gives $a_k=2^k-k-1$.

Take $k=4$. There are at most $O(V^3)$ tuples with some $h_i=0$, contributing $O(V^4)$ to the outer sum. On all others the phase is linear with slope $120\alpha h_1h_2h_3h_4$. Put $u=120|h_1h_2h_3h_4|$. By the geometric series formula and $|\sin\pi z|\ge 2\|z\|$, the inner sum satisfies
\[
\Big|\sum_{x\in I_{\mathbf h}}e(\pm\alpha ux)\Big|\le \min\Big(V,\frac{1}{2\|\alpha u\|}\Big),
\]
where one takes $V$ if the denominator vanishes. For fixed $u$, each of the first three absolute values has at most $\tau(u)$ choices, and the last is then determined; including signs gives at most $16\tau(u)^3$ tuples. Section 8.1 gives
\[
|S|^{16}\ll_\epsilon V^{11+\epsilon}\Big(V^4+\sum_{1\le u\le 120V^4}\min\Big(V,\frac{1}{2\|\alpha u\|}\Big)\Big).
\]

\subsection{Spacing estimate using the reduced fraction}
If $q=1$ or $q>V^5$ the trivial bound $|S|\le V$ suffices. Otherwise split the $u$ into intervals of $\lfloor q/2\rfloor$ consecutive integers. Within an interval, distinct $u,u'$ have difference $d$ with $0<|d|\le q/2$, so
\[
\|\alpha d\|\ge \|ld/q\|-|d|/q^2\ge 1/(2q).
\]
Thus the points are pairwise at distance at least $1/(2q)$ on the circle. Splitting around zero by this length, each interval contains at most a bounded number of points; the nearest point contributes $V$ and the rest are estimated by the harmonic series, giving $O(V+q\log(2q))$ per interval. The number of intervals is $O(1+V^4/q)$. Substituting and absorbing logarithms into arbitrarily small powers gives
\[
|S|^{16}\ll_\epsilon V^{16+2\epsilon}(V^{-1}+q^{-1}+qV^{-5}).
\]
Taking the sixteenth root and adjusting $\epsilon$ gives (A.1).

\section{Complement: weakening LPS to finiteness of primitive nontrivial solutions}

\begin{prop}
Under (H), suppose that for every prime $m\ge 5$ and for $m=9$ the equation
\[
a^m+b^m=c^m+d^m \tag{B.1}
\]
has only finitely many primitive nontrivial positive integer solutions. Then Theorem 1 still holds. If only the fifth-power case is considered, it suffices to assume this finiteness for $m=5$ to deduce that almost all prime squares lie outside $\R_5$.
\end{prop}

Here primitive means $\gcd(a,b,c,d)=1$, and nontrivial means $\{a,b\}\ne\{c,d\}$ as multisets. Identifying solutions over positive rationals by common scaling, each such class has a unique primitive positive integer representative: clear denominators and then divide by the overall greatest common divisor. Two primitive integer quadruples differing by a reduced multiple $u/v$ would have $v$ dividing all coordinates of the first and $u$ dividing all coordinates of the second, hence $u=v=1$.

\subsection{Rechecking the only step that uses LPS}
In the main proof of Theorem 1, (1.1) was invoked only in Section 6.3. All other steps remain. If $r=2$ and a feasible point exists, that section constructs infinitely many distinct rational parameters $T$ at which
\[
x(T)^m+1=(L(T)y(T))^m+L(T)^m,\qquad x(T),y(T),L(T)>0.
\]
Here $L(T)$ only needs to be a positive rational at these specialized points. If infinitely many specializations were trivial, the two pairing relations of Section 6.3 would already imply $G=1$ or $G=x^m$ identically, contradicting $r=2$. Hence all but finitely many parameters give nontrivial solutions.

Moreover, $G$ is nonconstant on this curve in (6.1). Each fixed rational value has only finitely many preimages, since clearing denominators gives a nonzero polynomial equation. Hence $G(T)=L(T)^m$ has infinitely many distinct values. The projective solutions
\[
[x(T):1:L(T)y(T):L(T)]
\]
of the above equality have second coordinate fixed at $1$ and fourth coordinate taking infinitely many values, so there are infinitely many distinct primitive nontrivial solutions. This contradicts the finiteness hypothesis and completes the replacement of Section 6.3. In the fifth-power case only, one fixes the exponent directly by Section 2 and then uses Sections 6--12 and the summation of Section 13.

\subsection{An alternative way to avoid even exponents using prime squares}
One may also keep the candidate $p^2$ and restrict to $p\equiv 3\pmod 4$. If $n$ is even and $p\mid a^n+b^n$ while $p\nmid b$, then $((a/b)^{n/2})^2\equiv -1\pmod p$, contradicting $p\equiv 3\pmod 4$. If $p\mid b$ then $p\mid a$. Factoring out the highest common power of $p$ in the two bases shows $v_p(a^n+b^n)=n\min(v_p(a),v_p(b))$. Hence the square of such a prime is avoided by every even $n\ge 4$. By the prime number theorem in arithmetic progressions modulo $4$, there are about $X/(2\log X)$ such primes up to $X$. Combined with (13.1) for $A=1$, the squares of primes of relative density $1$ are simultaneously avoided by all $n\ge 5$.

\end{document}